\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amssymb,amsfonts,amsmath,amsthm}
\usepackage{anysize}
\usepackage{color,mathrsfs,txfonts,latexsym,indentfirst,microtype}
\usepackage{needspace}
\usepackage[hyperfootnotes=false]{hyperref}
\hypersetup{
colorlinks=true,
linkcolor=blue,
citecolor=blue,
urlcolor=blue,
linktoc=all,
pdftitle={An explicit uniform gap for Erd\H{o}s--Szekeres products},
pdfauthor={Ziming Wang},
pdfsubject={A lower bound for products of binomials on the unit circle},
pdfkeywords={Erdos--Szekeres products, power sums, unit circle, Mellin transform}
}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\AtBeginDocument{%
\setlength{\abovedisplayskip}{9pt plus 2pt minus 3pt}%
\setlength{\belowdisplayskip}{9pt plus 2pt minus 3pt}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\osc}{\operatorname{osc}}

\begin{document}
\title{\bfseries\Large An explicit uniform gap for Erd\H{o}s--Szekeres products%
\footnotetext{\hspace{-0.35cm}2020 \textit{Mathematics Subject Classification}.
Primary 42A05. Secondary 11C08, 30C15.\endgraf
\textit{Key words and phrases.}\ Erd\H{o}s--Szekeres products, power sums, unit circle, Mellin transform.}}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\maketitle
\vspace{-0.8cm}
\begin{center}
\begin{minipage}{13cm}
{\small\textbf{Abstract}\quad
For arbitrary positive integers $a_1,\ldots,a_n$, $n\ge2$, we prove that
the maximum of $\prod_{i=1}^n |1-z^{a_i}|$ on the unit circle exceeds
$(2+10^{-100})\sqrt n$. Repetitions are allowed.
We show that when the sum of the absolute coefficients is close to its
lower bound $2n$, a fixed proportion of their mass must stay away from
the two ends of the coefficient range. A polynomial of small degree forces
a Laplace integral to have a prescribed profile on a long interval.
A Mellin transform evaluated at one rational ordinate rules out this profile.
}
\end{minipage}
\end{center}

\tableofcontents

\Needspace{14\baselineskip}
\section{Introduction}
\subsection{Background and motivation}
For a list of $n$ positive integers, define
\begin{equation}\label{product}
 P(z)=\prod_{i=1}^n(1-z^{a_i})=\sum_{k=0}^N c_k z^k,\quad
 N=\sum_{i=1}^n a_i,\quad M=\max_{|z|=1}|P(z)|.
\end{equation}
Write $f(n)$ for the infimum of $M$ over these lists.
Erd\H{o}s and Szekeres~\cite{ES} asked for the growth of $f(n)$.
Bourgain and Chang~\cite{BC} discussed the general lower bound and
obtained estimates for special families of distinct exponents.
Tang~\cite[Theorems~1.2 and 3.2]{Tang} proved
$$
                       f(n)\ge2\sqrt n .
$$
His proof combines a count using equal power sums with the inequality
of O'Hara and Rodriguez~\cite{OR} for polynomials with all zeros on the
unit circle.

\subsection{Main results}
\begin{theorem}\label{main}
For every list of positive integers of length $n\ge2$,
\begin{equation}\label{gap}
                M>(2+10^{-100})\sqrt n .
\end{equation}
Consequently $f(n)\ge(2+10^{-100})\sqrt n$ for all $n\ge2$.
\end{theorem}

Here $f(1)=2$. The result allows repeated exponents of arbitrary size.
It leaves open whether $f(n)/\sqrt n$ tends to infinity.

The problem sheet P385 in the collection curated by Ivanisvili
\cite[Section~3]{Bank} describes a stability estimate in terms of the
second moment of the normalized coefficient positions. It records
strict improvements at each fixed $n\ge2$, and identifies a uniform
improvement as a remaining question. We use that choice of moment
and deduce the form of stability needed below from the Blaschke product
method of Saff and Sheil-Small~\cite[Theorem~1]{Saff}. The key additional step is
a uniform restriction on the coefficient distribution. Put
\begin{equation}\label{moments}
 x_k=1-\frac{2k}{N},\quad
 2r=\sum_k|c_k|,\quad E=\sum_k c_k^2,\quad
 s=\frac{1}{E}\sum_k x_k^2 c_k^2.
\end{equation}

\begin{theorem}\label{structure}
For $n\ge10^{32}$ and $r\le(1+10^{-34})n$ we have
\begin{equation}\label{spread}
                    \sum_k(1-x_k^2)|c_k|>4\cdot10^{-33}n .
\end{equation}
\end{theorem}

The second theorem uses no hypothesis on $M$. Its conclusion is incompatible
with the distribution required by near equality in Tang's bound. The small
constants here allow a direct verification with elementary error bounds.

\subsection{Organization}
Section~\ref{prelim} proves Theorem~\ref{main} assuming Theorem~\ref{structure}.
Section~\ref{laplace} relates the coefficients to the exponents by a
Laplace integral. Section~\ref{control} estimates its maximum and recovers
the profile forced by concentration. Section~\ref{mellin} proves
Theorem~\ref{structure} by comparing two Mellin integrals.
Section~\ref{cert} gives the finite arithmetic used in the comparison.

\subsection{Notation}
All logarithms are natural. Complex powers of positive numbers use the real
logarithm. The sums over $k$ in \eqref{moments} run from $0$ to $N$.
Sums and products over multisets count multiplicity. We denote normalized
arc length on the unit circle by $dm$. For an interval $I$ we write
$\osc_I G=\sup_I G-\inf_I G$.

\section{Power sums and stability}\label{prelim}
\subsection{The two multisets}
Let $X$ consist of $c_k$ copies of $x_k$ for every $c_k>0$ and let
$Y$ consist of $-c_k$ copies of $x_k$ for every $c_k<0$. The identity
\begin{equation}\label{exp}
 \sum_{x\in X}e^{tx}-\sum_{y\in Y}e^{ty}
     =e^tP(e^{-2t/N})=\prod_{i=1}^n 2\sinh(a_i t/N)
\end{equation}
shows that $X,Y$ have the same power sums of degrees $0,\ldots,n-1$.
In particular each has size $r$. If $r<n$, Newton's identities force
the multisets to agree, which contradicts disjointness and $c_0=1$.
This is Tang's multiplicity argument. Integrality now gives
\begin{equation}\label{tang}
                         E\ge 2r\ge 2n .
\end{equation}
Define $p_X(z)=\prod_{x\in X}(z-x)$ and $p_Y$ similarly.
Equality of the elementary symmetric functions through order $n-1$ gives
\begin{equation}\label{degree}
                     Q=p_Y-p_X\ne0,\quad \deg Q\le r-n.
\end{equation}

Since $c_{N-k}=(-1)^n c_k$, the union of the multisets is symmetric about
zero. Their first power sums agree when $n\ge2$, so each of those sums
vanishes. No symmetry of either multiset separately is needed.

\subsection{Near equality in the norm inequality}
\begin{lemma}\label{stability}
For the products in \eqref{product},
\begin{equation}\label{stab}
                  1-\frac{2E}{M^2}\ge\frac{(1-s)^3}{8} .
\end{equation}
\end{lemma}

\begin{proof}
Following~\cite[(5)--(7)]{Saff}, let $U=zP'/N$ and $V=P-U$.
For $Q_0$ of degree at most $N$ write
$Q_0^*(z)=z^N\overline{Q_0(1/\bar z)}$.
Since $P^*=(-1)^n P$, we have $U^*=(-1)^n V$.
All zeros of $U$ are in the closed disc by the Gauss--Lucas theorem.
Thus after cancelling the boundary zeros, $B=U/V$ is analytic on a
neighbourhood of the closed disc and has modulus one on the circle.
Since $B(0)=0$, it preserves normalized Haar measure $dm$ on the circle.
Indeed the averages of $B^j$ vanish for all positive integers $j$, and
the negative moments follow by conjugation.

The function $F(t)=i^n e^{-iNt}P(e^{2it})$ is a real trigonometric
polynomial of degree $N$. On the circle
$$
   4|V(e^{2it})|^2=F(t)^2+N^{-2}F'(t)^2\le M^2.
$$
For the identity use $P=U+V$ and $F'=iN i^ne^{-iNt}(U-V)$.
For the inequality, if the right-hand bound failed at some $t_0$,
the sinusoid of frequency $N$ matching both $F$ and $F'$ at $t_0$
would have amplitude greater than $M$. Its difference from $F$ would
alternate in sign at $2N$ successive extrema and would have a multiple
zero at $t_0$. This point lies strictly between two consecutive extrema.
The number of zeros there, counted with multiplicity, is odd and hence
at least three. The total over one period would exceed $2N$.

Write $W=4|V|^2/M^2$. Then $0\le W\le1$ and
\begin{equation}\label{inner}
 \frac E{M^2}=\int W\,\frac{1+\operatorname{Re}B}{2}\,dm,\quad
 \int W\,dm=(1+s)\frac E{M^2}.
\end{equation}
The first formula follows from $P=V(1+B)$. For the second,
$4(1-k/N)^2=(1+x_k)^2$ and $\sum_k x_k c_k^2=0$ by symmetry.
The unweighted mean of $(1+\operatorname{Re}B)/2$ is $1/2$.
Thus $E/M^2\le1/2$. Write $A=\int W\,dm$ and
$W_0=\mathbf 1_{\{\operatorname{Re}B\ge\cos(\pi A)\}}$. Then
$\int W_0\,dm=A$ and
$(W_0-W)(\operatorname{Re}B-\cos(\pi A))\ge0$. Hence
$$
 \frac{2E}{M^2}=A+\int W\operatorname{Re}B\,dm
 \le A+\frac{\sin(\pi A)}{\pi}.
$$
By \eqref{inner}, $d=1-A\ge(1-s)/2$. Euler's sine product
\cite[4.22.1]{DLMF} gives $\sin(\pi d)/\pi\le d(1-d^2)$ on $[0,1]$.
This yields \eqref{stab}.
\end{proof}

\subsection{Deduction of the uniform gap}

\begin{proof}[Proof of Theorem~\ref{main} assuming Theorem~\ref{structure}]
Suppose $M\le(2+\delta)\sqrt n$, with $\delta=10^{-100}$.
By \eqref{tang} and \eqref{stab},
\begin{equation}\label{small}
\begin{aligned}
 1-\frac{2E}{M^2}&\le 1-(1+\delta/2)^{-2}\le\delta,\\
 2n\le 2r\le E&\le 2n(1+2\delta),\quad 1-s<10^{-33}.
\end{aligned}
\end{equation}
For $n\ge10^{32}$, Theorem~\ref{structure} applies. But
$\sum_k(1-x_k^2)|c_k|\le E(1-s)<4\cdot10^{-33}n$ by integrality.

For $2\le n<10^{32}$, integrality in \eqref{small} gives $E=2r=2n$.
Every nonzero coefficient is $1$ or $-1$. Set
$A_0(z)=\sum_{k\le N/2} c_k z^k$. For the sum of absolute coefficients,
$$
 \|V-A_0\|_{\ell^1}
  =\sum_k|c_k|\min(k/N,1-k/N)\le E(1-s)/2.
$$
The coefficients of $V$ and $A_0$ are bounded by one. Expanding the
difference of their squared moduli in two terms, we see that each
Fourier coefficient of $|V|^2-|A_0|^2$ has modulus at most $E(1-s)<1/5$.
By symmetry at least two of the $2n$ nonzero terms belong to $A_0$.
At the frequency $\deg A_0>0$, the Fourier coefficient of $|A_0|^2$
has modulus one. The corresponding coefficient of $|V|^2$ therefore
has modulus greater than $4/5$.

On the other hand $M^2/4-|V|^2$ is nonnegative. Its constant term
dominates the modulus of every Fourier coefficient and by \eqref{inner}
is at most
$$
 \frac{M^2-(1+s)E}{4}\le n(2\delta+(1-s)/2)<1/10.
$$
This contradiction covers the remaining values of $n$.
\end{proof}

\section{A polynomial of small degree and a Laplace integral}\label{laplace}

\subsection{The logarithmic ratio}
For the rest of the proof suppose that Theorem~\ref{structure} fails.
Thus
\begin{equation}\label{hyp}
 n\ge10^{32},\quad r-n\le10^{-34}n,\quad
 \sum_k (1-x_k^2)|c_k|\le 4\cdot10^{-33}n.
\end{equation}
We shall work on the fixed interval
$$
 T=10^{29},\quad I=[1+(16T)^{-1},1+16T].
$$
Normalize the exponents by setting $w_i=na_i/N$, so their average is one.
Put $K=\prod_i2w_i$ and define
$$
 F_n(u)=\frac1n\sum_i\log\frac{\sinh(w_i u)}{w_i u},\quad
 g_n(u)=\log u+F_n(u),\quad
 J_n(z)=\max_{u>0}\{g_n(u)-zu\}\quad(z>1).
$$
Integrating \eqref{exp} at $t=nu$ against $e^{-nzu}\,du/u$ and pairing
the $r$ terms on each side gives
\begin{equation}\label{integral}
\begin{aligned}
 L_n(z)=\log\frac{p_Y(z)}{p_X(z)}
 &=\int_0^\infty e^{-n(z-1)u}\prod_i(1-e^{-2w_i u})\,\frac{du}{u}\\
 &=K\int_0^\infty \exp(n(g_n(u)-zu))\,\frac{du}{u}.
\end{aligned}
\end{equation}
Here one uses $\int_0^\infty(e^{-au}-e^{-bu})\,du/u=\log(b/a)$
for $a,b>0$, by integration in the parameter. In particular
$Q(z)=p_X(z)(e^{L_n(z)}-1)>0$ for $z>1$.
The product in the first integral is bounded by $(2u)^n$ since
$\prod_i w_i\le1$, and also by one. Splitting at $u=1/4$, we get on $I$
$$
 0<L_n(z)\le 2^{-n}/n+\frac{4e^{-n(z-1)/4}}{n(z-1)}<2,
$$
where $n(z-1)\ge 10^{32}/(16T)>62$.

\subsection{Uniform control of the maximum}
The function $z_n(u)=g_n'(u)=n^{-1}\sum_i w_i\coth(w_i u)$ decreases
strictly from infinity to one. Since $0<\coth v-1/v<1$ for $v>0$,
we have $0<F_n'<1$. The unique maximizer $u_n(z)$ satisfies
\begin{equation}\label{peak}
 z_n(u_n(z))=z,\quad 1/z\le u_n(z)\le1/(z-1),\quad J_n'(z)=-u_n(z).
\end{equation}

\begin{lemma}\label{uniform}
For $G(z)=n^{-1}\log p_X(z)+J_n(z)$ we have
\begin{equation}\label{approx}
 \left|\frac1n\log\frac{Q(z)}K-G(z)\right|\le\frac{\log n+7}{n}
                  \quad(z\in I).
\end{equation}
\end{lemma}

\begin{proof}
Set $v=\log u$ and $\phi(v)=g_n(e^v)-ze^v$. Then
$1-zu\le\phi'(v)\le1-(z-1)u$. On the interval of length $1/n$
immediately to the left of $\log u_n(z)$, we have
$\phi(v)\ge J_n(z)-1/n$.
For $u<1/(2z)$ the derivative is at least $1/2$, and for $u>2/(z-1)$
it is at most $-1$. The two tails of the integral in $v$ thus contribute
at most $(3/n)e^{nJ_n(z)}$ in total. The intervening interval has length
$\log(4z/(z-1))\le\log(4(1+16T))<100$. Hence
$$
 \frac{e^{-1}}n\le\frac{L_n(z)}{K e^{nJ_n(z)}}\le101 .
$$
Use $1\le(e^{L_n}-1)/L_n\le e^2$ in the formula for $Q$ to obtain
\eqref{approx}. Keeping $K$ inside the logarithm avoids any need for
a uniform lower bound on the product of the $w_i$.
\end{proof}

\section{The profile forced by concentration}\label{control}

\subsection{Interpolation on a short interval}
\begin{lemma}\label{oscillation}
Under \eqref{hyp}, $\osc_I G<2\cdot10^{-30}$.
\end{lemma}
\begin{proof}
By \eqref{peak} and $0<p_X'/p_X\le r/(z-1)$, a Lipschitz constant
for $G$ on $I$ is $48T$. Choose a subinterval $I_0$ of length
$\ell=10^{-40}/(50T)$ containing a minimum point of $G$.
Let $m=\deg Q$. If $m>0$, interpolation at $m+1$ equally spaced nodes
including the endpoints of $I_0$ gives
$$
 \sup_I|Q|\le
 \left(\frac{m|I|}{\ell}\right)^m
 \sum_{j=0}^m\frac{\sup_{I_0}|Q|}{j!(m-j)!}
 \le\left(\frac{2e|I|}{\ell}\right)^m\sup_{I_0}|Q| .
$$
Indeed the absolute denominator of the $j$th Lagrange polynomial is
$(\ell/m)^m j!(m-j)!$, and $m!\ge(m/e)^m$. The last bound holds
also for $m=0$. Since $\log(2e|I|/\ell)<250$, we obtain from
\eqref{degree}, \eqref{hyp} and \eqref{approx}
$$
 \osc_I G\le48T\ell+250\cdot10^{-34}+\frac{2(\log n+7)}n
                 <2\cdot10^{-30}.
$$
In the last step $(\log n+7)/n$ is decreasing and $\log(10^{32})<75$.
\end{proof}

\subsection{Replacing the coefficients by endpoint masses}
For $x\in[-1,1]$ and $z>1$ we have
$$
 0\le \log(z-x)-\frac{1+x}{2}\log(z-1)-\frac{1-x}{2}\log(z+1)
       \le\frac{1-x^2}{2(z-1)} .
$$
The lower bound is concavity. For the upper bound discard the nonpositive
term $\tfrac{1-x}{2}\log((z-x)/(z+1))$ and use $\log(1+t)\le t$.
Sum over $X$, using its vanishing first moment, \eqref{hyp} and
$\tfrac12|\log(z^2-1)|\le100$ on $I$. We obtain
$$
 \left|\frac1n\log p_X(z)-\tfrac12\log(z^2-1)\right|
 \le 10^{-32}+\frac{\eta}{z-1},\quad \eta=2\cdot10^{-33}.
$$
Put
$$
 J_*(z)=-1-\tfrac12\log(z^2-1),\quad C_0=1+\min_I G,\quad
 \epsilon=3\cdot10^{-30}.
$$
Lemma~\ref{oscillation} now gives
\begin{equation}\label{Jbound}
 |J_n(z)-J_*(z)-C_0|\le\epsilon+\eta/(z-1)\quad(z\in I).
\end{equation}

\subsection{Returning to the exponent variable}
Set $g_*(u)=\min_{z>1}(J_*(z)+zu)$ and $F_*(u)=g_*(u)-\log u$.
The inverse of $u_*(z)=-J_*'(z)=z/(z^2-1)$ is
$z_*(u)=(1+\sqrt{1+4u^2})/(2u)$. This is the unique minimizer, so
\begin{equation}\label{der}
 F_*'(u)=z_*(u)-1/u=\frac{\sqrt{1+4u^2}-1}{2u}.
\end{equation}

\begin{lemma}\label{profile}
For $1/T\le u\le T$,
\begin{equation}\label{Dbound}
 |F_n(u)-F_*(u)-C_0|\le\epsilon+16u\eta .
\end{equation}
\end{lemma}
\begin{proof}
Both $z_0=1+1/(16u)$ and $z_1=1+1/(8u)$ belong to $I$.
The ratio $(z_1^2-1)/(z_0^2-1)$ is at least two. Hence \eqref{Jbound} gives
$$
 J_n(z_0)-J_n(z_1)\ge\tfrac12\log2-2\epsilon-24T\eta>1/16.
$$
This difference is at most $(z_1-z_0)u_n(z_0)$ since $u_n$ decreases.
Thus $u_n(z_0)>u$, or $z_n(u)>z_0$. Also $z_n(u)\le1+1/u$.
The explicit formula gives $z_0<z_*(u)\le1+1/u$.

By definition $J_n(z)+zu\ge g_n(u)$, with equality at $z_n(u)$.
Both minimizations defining $g_n$ and $g_*$ can therefore be restricted
to $[z_0,1+1/u]\subset I$. On this common interval the right side of
\eqref{Jbound} is at most $\epsilon+16u\eta$. Comparing the two minima
proves \eqref{Dbound}.
\end{proof}

\section{A Mellin transform obstruction}\label{mellin}

\subsection{Comparison at a fixed frequency}
Take
$$
 \gamma=1413472514173469/10^{14},\quad \alpha=\tfrac12+i\gamma,
$$
and use positive real bases for all powers. Define
$$
 I_n=\int_0^\infty u^{\alpha-1}(F_n'(u)-1)\,du,\quad
 I_*=\int_0^\infty u^{\alpha-1}(F_*'(u)-1)\,du.
$$
The choice of ordinate makes the transform associated with the hyperbolic
sine small. We verify the required bound by a finite sum. We use no
assumption about the location of a zero of the zeta function.

\begin{lemma}\label{close}
Under \eqref{hyp}, $|I_n-I_*|<5\cdot10^{-14}$.
\end{lemma}
\begin{proof}
Both derivatives lie in $[0,1]$ and are at least $1-1/u$ by the formulas
for $z_n,z_*$. Thus the integrals converge absolutely and
$D=F_n-F_*$ satisfies $|D'|\le\min(1,1/u)$. The tails outside $[1/T,T]$
contribute at most $4/\sqrt T$ to the difference. On the remaining interval
integrate by parts against $D-C_0$. By \eqref{Dbound} the two boundary terms
are bounded in total by $2(\epsilon+16\eta)\sqrt T$. The integral is bounded by
$$
 |\alpha-1|\int_{1/T}^T u^{-3/2}(\epsilon+16u\eta)\,du
          \le 30(\epsilon+16\eta)\sqrt T .
$$
Since $|\alpha-1|<15$, allowing a little slack gives
$$
 |I_n-I_*|\le 4/\sqrt T+34(\epsilon+16\eta)\sqrt T<5\cdot10^{-14}.
$$
\end{proof}

\subsection{A lower bound for the limiting profile}
\begin{lemma}\label{lower}
We have $|I_*|>10^{-13}$.
\end{lemma}
\begin{proof}
Integrating by parts and using $v=F_*'(u)$ in \eqref{der} gives
$u=v/(1-v^2)$. The boundary terms vanish by the preceding derivative
bounds. On setting $t=v^2$, the beta integral \cite[5.12.1]{DLMF} gives
$$
 I_*=-\frac1\alpha\int_0^1\left(\frac v{1-v^2}\right)^\alpha\,dv
   =-\frac{\Gamma((1+\alpha)/2)\Gamma(1-\alpha)}
              {2\alpha\,\Gamma((3-\alpha)/2)}.
$$
Apply the duplication formula to $\Gamma(1-\alpha)$ and the recurrence
to $\Gamma((3-\alpha)/2)$. Since $(1+\alpha)/2$ and $1-\alpha/2$
are conjugate, this yields
$$
 |I_*|=\frac{|\Gamma(3/4+i\gamma/2)|^2}
                {\sqrt{2\pi}(1/4+\gamma^2)}.
$$
Jensen's inequality for $x^{-1/4}$ under the exponential probability
density $e^{-x}$ gives $\Gamma(3/4)\ge1$. By the modulus product
\cite[5.8.3]{DLMF} and reflection formula \cite[5.5.3]{DLMF},
$$
 \frac{|\Gamma(3/4+iy)|^2}{\Gamma(3/4)^2}
 =\prod_{l=0}^\infty\left(1+\frac{y^2}{(l+3/4)^2}\right)^{-1}
 \ge\frac{|\Gamma(1/2+iy)|^2}{\pi}=\frac1{\cosh(\pi y)} .
$$
Since $14<\gamma<14.2$, $3<\pi<22/7$ and $2.7<e<2.72$, we have
$\cosh(\pi\gamma/2)<e^{23}<10^{10}$. Hence
$|I_*|>1/(3\cdot225\cdot10^{10})>10^{-13}$.
\end{proof}

\subsection{A uniform upper bound for every list of exponents}
Put
\begin{equation}\label{sum}
 S_{64}=\sum_{k=0}^{63}2^{-k-1}
             \sum_{j=0}^k(-1)^j\binom{k}{j}(j+1)^{-\alpha}.
\end{equation}
The following arithmetic estimate is proved in Section~\ref{cert}.
\begin{lemma}\label{finite}
For the above $\alpha$ one has $|S_{64}|<2\cdot10^{-14}$.
\end{lemma}

\begin{lemma}\label{upper}
For every list of positive exponents, $|I_n|<10^{-18}$.
\end{lemma}
\begin{proof}
Write $h(x)=1/x-1/(e^x-1)$ and
$H(\alpha)=\int_0^\infty x^{\alpha-1}h(x)\,dx$. The function $h$ is
bounded near zero and $O(1/x)$ at infinity. The formula for $F_n'$ gives
$$
 F_n'(u)-1=-\frac1n\sum_i 2w_i h(2w_i u),\quad
 I_n=-2^{1-\alpha}H(\alpha)\frac1n\sum_i w_i^{1-\alpha}.
$$
Since $n^{-1}\sum_i\sqrt{w_i}\le1$, we have $|I_n|\le\sqrt2\,|H(\alpha)|$.
The identity $2h(2x)-h(x)=1/(e^x+1)$ yields
$$
 (2^{1-\alpha}-1)H(\alpha)=\int_0^\infty\frac{x^{\alpha-1}}{e^x+1}\,dx .
$$
Use the finite geometric expansion
$$
 \frac1{e^x+1}=\sum_{k=0}^{63}\frac{e^{-x}(1-e^{-x})^k}{2^{k+1}}
                   +\frac{((1-e^{-x})/2)^{64}}{e^x+1}.
$$
Termwise integration of the finite sum gives $\Gamma(\alpha)S_{64}$.
The remainder in the integral has modulus at most $2^{-64}\sqrt\pi$ by
comparison with $2^{-64}x^{-1/2}e^{-x}$. Reflection gives
$$
 |\Gamma(\alpha)|^2=\frac{\pi}{\cosh(\pi\gamma)}<8e^{-42}<10^{-16}.
$$
Finally $|2^{1-\alpha}-1|\ge\sqrt2-1>2/5$. By Lemma~\ref{finite},
$$
 |I_n|<\tfrac32\cdot\tfrac52
       \left(10^{-8}\cdot2\cdot10^{-14}+2/2^{64}\right)<10^{-18}.
$$
\end{proof}

\begin{proof}[Proof of Theorem~\ref{structure}]
Under \eqref{hyp}, Lemmas~\ref{close} and~\ref{upper} imply
$|I_*|<5\cdot10^{-14}+10^{-18}$, contradicting Lemma~\ref{lower}.
\end{proof}

\section{Rational verification of the finite sum}\label{cert}
\subsection{Approximating the powers}
\begin{proof}[Proof of Lemma~\ref{finite}]
Collecting the terms of \eqref{sum}, we obtain
$$
 S_{64}=2^{-64}\sum_{a=1}^{64}d_a a^{-\alpha},\quad
 d_a=(-1)^{a-1}\sum_{k=a-1}^{63}2^{63-k}\binom{k}{a-1}.
$$
The absolute weights sum to $2^{-64}\sum_a|d_a|=32$ by the binomial
theorem. The following formulas specify rational arithmetic throughout.

Let $D_0=10^{30}$. For each $a$ choose $k$ by $2^k\le a<2^{k+1}$,
put $y=(a-2^k)/(a+2^k)$ and define
$$
 L(y)=2\sum_{j=0}^{31}\frac{y^{2j+1}}{2j+1},\quad
 t=\left\lfloor D_0\gamma(k L(1/3)+L(y))\right\rfloor .
$$
For $0\le y\le1/3$ the remainder in $2\operatorname{arctanh}y$
is bounded by $\tau=2(1/3)^{65}/(65(1-1/9))$. Since $k\le6$,
$$
 0\le t/D_0<60,\quad |\gamma\log a-t/D_0|\le7\gamma\tau+1/D_0 .
$$
For the first bound one may use $\log2\le L(1/3)+\tau<7/10$.
Define
$$
 Z=\sum_{j=0}^{270}\frac{(-it/D_0)^j}{j!},\quad
 ab^2\le D_0^2<a(b+1)^2,\quad b\in\mathbb Z_{\ge0}.
$$
The Taylor remainder along the real parameter is at most $60^{271}/271!$
since the derivatives of $e^{-ix}$ have modulus one.
Take $X_a=\lfloor b\operatorname{Re}Z\rfloor$ and
$Y_a=\lfloor b\operatorname{Im}Z\rfloor$. Substituting $b/D_0$ for
$a^{-1/2}$ costs at most $1/D_0$. The phase error is controlled by
$|e^{ix}-e^{iy}|\le|x-y|$, and the final two roundings cost at most
$2/D_0$. Thus
$$
 \left|a^{-\alpha}-\frac{X_a+iY_a}{D_0}\right|
 \le7\gamma\tau+4/D_0+60^{271}/271!<5\cdot10^{-30}.
$$

\noindent\textit{Integer comparison.}
For reproducibility, one may compute $Z$ by starting with $Z_{270}=1$
and iterating $Z_{j-1}=1-itZ_j/(jD_0)$ from $j=270$ down to $1$.
Then $Z=Z_0$. No rounding occurs during this recursion.
Summing the integers just defined gives
$$
\begin{aligned}
 X=\sum_a d_aX_a&=52638078635080320558482817814737531,\\
 Y=\sum_a d_aY_a&=-172040012878593690289454099751673326 .
\end{aligned}
$$
For $D=2^{64}D_0$, direct comparison gives $10^{28}(X^2+Y^2)<D^2$.
The weighted approximation error is less than $2\cdot10^{-28}$.
Thus $|S_{64}|<10^{-14}+2\cdot10^{-28}<2\cdot10^{-14}$.
\end{proof}

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}